\documentclass[11pt,a4paper]{article}
\usepackage[margin=18.5mm,top=21mm,bottom=22mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{float}
\usepackage[hidelinks]{hyperref}
\usepackage{fancyhdr}
\usepackage{titling}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\N}{\mathbb{N}}
\newcommand{\CA}{\mathrm{CA}}
\title{Unbounded Prime-Factor Jumps in Fixed-Level\\Colossally Abundant Contact Sets}
\author{Louis Milhiet}
\date{December 2026 (revised preprint; first posted November 2026)}
\hypersetup{pdftitle={Unbounded Prime-Factor Jumps in Fixed-Level Colossally Abundant Contact Sets},pdfauthor={Louis Milhiet},pdfsubject={Independent researcher; ORCID: 0009-0008-0059-3244; 2020 MSC: Primary 11N64; Secondary 11A25, 11N05},pdfkeywords={colossally abundant numbers, arithmetic functions, prime clusters, supporting lines, prime-factor jumps}}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
For the fixed-level contact sets introduced by Musin [3], we study the supporting-line contacts of classical colossally abundant integers, with abscissa the $\alpha$-th power of $\log n$ and ordinate the $k$-th power of $\sigma(n)/n$. For every fixed positive integer $k$ and $0<\alpha<1$, consecutive contacts have quotients with arbitrarily many distinct prime factors, even after discarding any finite initial segment. We recall the infinitude and divisibility properties of these sets. The proof combines Maynard's quantitative prime-cluster theorem, the classical prime-power transition structure and a strict slope inequality. The endpoint $\alpha=1$ is not resolved here.
\end{abstract}
\section*{Introduction and main result}
Musin [3, v1, \S3.7, p. 14] asks whether quotients of consecutive contacts within a fixed level can have arbitrarily many distinct prime factors. This differs from the variation of first contacts with the order [3, v1, Theorem 3.12]. Infinitude, divisibility and classical uniqueness belong to Musin's framework [3, v1, Theorem 3.9 and Corollary 3.10; v2, Theorem 3.6]. We recall the supporting arguments to handle the cutoff and all maximizing ties. Our contribution is the use of clean CA transition blocks and strict slope reversal, together with Maynard's theorem, to answer the fixed-level question for $0<\alpha<1$.

All logarithms are natural. For $n\in\N^*$, define
\[
\sigma(n)=\sum_{d\mid n}d,\qquad \rho(n)=\frac{\sigma(n)}{n}.
\]
A positive integer is classically colossally abundant (CA) if it globally maximizes $\rho(n)n^{-\varepsilon}$ for some real $\varepsilon>0$. We include all maximizers at a tied parameter. Let $\CA$ denote their set, and put
\[
n_*=55440,\qquad D=\{n\in\CA\mid n\ge n_*\}.
\]
For fixed $k\in\N^*$ and $\alpha\in]0,1[$, set
\[
X(n)=(\log n)^\alpha,\qquad Y(n)=\rho(n)^k.
\]
Write $C_{k,\alpha}$ for the contact set: it consists of those $n\in D\setminus\{n_*\}$ for which some $\lambda\ge0$ satisfies
\[
Y(n)-\lambda X(n)\ge Y(m)-\lambda X(m)\qquad(m\in D).
\]
Thus the reference point $n_*$ participates in the comparisons but is not itself a contact. The notation $C_{k,\alpha}$ makes the dependence on $k$ and $\alpha$ explicit; it corresponds to Musin's contact construction [3, \S2.2], with the reference point excluded.

\begin{theorem}[Fixed-level cofinal prime-factor jumps]
For every fixed integer $k\in\N^*$ and every real $\alpha\in]0,1[$, the contact set $C_{k,\alpha}$ is infinite. If $b_1<b_2<\cdots$ is its exact increasing enumeration, then
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item $b_j\mid b_{j+1}$ for every $j\ge1$;
\item the successive quotients satisfy
\[
\forall M,J\in\N^*\quad\exists j\in\N^*,\ j\ge J:\qquad
\omega\left(\frac{b_{j+1}}{b_j}\right)\ge M.
\]
Equivalently, (ii) states that
\[
\limsup_{j\to\infty}\omega\left(\frac{b_{j+1}}{b_j}\right)=+\infty.
\]
Here $\omega$ counts distinct prime divisors.
\end{enumerate}
\end{theorem}

\paragraph{Proof outline.}
Maynard's theorem supplies short intervals containing as many primes as prescribed. Higher-prime-power transitions are sparse enough that some of these intervals contain none; the primes in such an interval then enter the classical CA optimization one by one, forming consecutive CA states. In the transformed $(X,Y)$ coordinates, their successive slopes eventually increase. Each intermediate state therefore lies below the chord joining its neighbors and cannot be a supporting-line contact. Two consecutive contacts bracketing the block must absorb all its new prime factors. The contact-uniqueness and parameter-order arguments below justify this bracketing, including the behavior at ties. The restriction $\alpha<1$ enters through strict concavity and a positive slope term; the endpoint $\alpha=1$ is not covered.

\section{Quantitative prime clusters}
We use Maynard's quantitative prime-cluster theorem [2, Theorem 3.4]. For any fixed requested count $m$ and fixed $\eta>0$, the theorem supplies an integer $K=K_m\le\exp(Cm)$, with $C$ absolute, before the admissible forms are selected. For admissible distinct linear forms $a_i v+h_i$ with positive integer coefficients in the ranges
\[
a_i\ll(\log x)^{1/\eta},\qquad h_i\ll x,
\]
it gives at least a positive constant times $y/(\log x)^K$ starts in $[x,x+y]$ for which at least $m$ form values are prime, provided $x$ is sufficiently large and $x^{7/12+\eta}\le y\le x$. Here admissibility means that no prime divides the product of the forms for every integer argument.

Fix $m\ge2$, choose $\eta=1/100$, and take $K$ as above. Put $L=K!$, $h_i=iL$ ($1\le i\le K$), and $H=KL$. For a prime $\ell\le K$, all shifts vanish modulo $\ell$, so the argument $v=1$ avoids zero; for $\ell>K$, at most $K<\ell$ residue classes are forbidden. Thus the forms $v+h_i$ are admissible, distinct and primitive, with positive fixed shifts. Taking $x=y=T$ satisfies the hypotheses for large $T$, since $7/12+1/100<1$. Consequently there is $c_m>0$ such that at least
\begin{equation}
\frac{c_m T}{(\log T)^K}
\end{equation}
integer starts $v\in[T,2T]$ have at least $m$ primes in $[v,v+H]$.

\section{Background: bounds and infinitude of contacts}
All sums and products indexed by $p$ are over primes. Write
\[
\theta(x)=\sum_{p\le x}\log p,\qquad \pi(x)=\sum_{p\le x}1.
\]
Every prime in $]n,2n]$ divides $\binom{2n}{n}$, whence
\[
\theta(2n)-\theta(n)\le\log\binom{2n}{n}\le 2n\log 2.
\]
Summing over dyadic intervals gives $\theta(x)\le4x$ for $x\ge2$. Splitting the prime count at $\sqrt{x}$, and using $\log x<2\sqrt{x}$, yields
\[
\pi(x)\le\sqrt{x}+\frac{2\theta(x)}{\log x}\le\frac{10x}{\log x}\qquad(x\ge2).
\]
Partial summation, together with $-\log(1-u)\le u+2u^2$ for $0\le u\le1/2$, gives
\begin{equation}
\sum_{p\le y}\frac{1}{p}\le10\log\log y+O(1),
\qquad \prod_{p\le y}\left(1-\frac1p\right)^{-1}\ll(\log y)^{10}.
\end{equation}
For large $n$ take $y=\log n$. If $r$ distinct prime divisors of $n$ exceed $y$, then $r\log y\le\log n=y$ and their contribution to the logarithm of the reciprocal Euler product is at most $2r/y\le2/\log y$. It follows that
\begin{equation}
\rho(n)\le\prod_{p\mid n}\left(1-\frac1p\right)^{-1}\ll(\log\log n)^{10},
\qquad \frac{Y(n)}{X(n)}\longrightarrow0.
\end{equation}
Every classical objective attains its maximum: by the divisor involution, $\rho(n)=\sum_{d\mid n}1/d\le1+\log n$, so $\rho(n)n^{-\varepsilon}\to0$ for each $\varepsilon>0$. Moreover $\rho$ is unbounded on the CA set. Indeed, $\rho(t!)\ge\sum_{a\le t}1/a\to\infty$.

Given $R>0$, choose $u$ with $\rho(u)>2R$ and $\varepsilon>0$ so small that $u^{-\varepsilon}>1/2$. A classical maximizer $N$ satisfies
\[
\rho(N)\ge\rho(N)N^{-\varepsilon}\ge\rho(u)u^{-\varepsilon}>R.
\]
For $R$ large enough such an $N$ lies in $D$ (the membership $n_*\in\CA$ is verified in Section 3).
\begin{lemma}[Infinitude of contacts]
The set $C_{k,\alpha}$ is infinite and unbounded. Every supporting parameter of a contact is positive.
\end{lemma}
\begin{proof}
For $\lambda>0$, (3) gives $Y(n)-\lambda X(n)\to-\infty$, so this objective attains a maximum on $D$. Fix $A\ge n_*$ and let $R_A=\max\{Y(n)\mid n\in D,\ n\le A\}$. Choose $m\in D$ with $Y(m)>R_A$ and then $\lambda>0$ such that $\lambda X(m)<Y(m)-R_A$. At $m$ the objective exceeds $R_A$, while every $n\in D$ with $n\le A$ has objective at most $R_A$. Thus all maximizers lie above $A$, yielding contacts arbitrarily far out. Finally, $Y$ is unbounded on $D$, so $\lambda=0$ cannot produce a maximum.
\end{proof}
\section{Classical thresholds and the reference integer}
For a prime $p$ and integer $a\ge1$ define
\[
S_a(p)=p+p^2+\cdots+p^a,\qquad
F(p,a)=\frac{\log(1+1/S_a(p))}{\log p}.
\]
The increment from exponent $a-1$ to $a$ in the classical objective is
\begin{equation}
\frac{\rho(p^a)p^{-a\varepsilon}}{\rho(p^{a-1})p^{-(a-1)\varepsilon}}
=\left(1+\frac{1}{S_a(p)}\right)p^{-\varepsilon}
=\exp((F(p,a)-\varepsilon)\log p).
\end{equation}
\begin{lemma}[Classical threshold rule]
At a parameter $\varepsilon>0$, a classical maximizing integer contains every prime-power increment $(p,a)$ with $F(p,a)>\varepsilon$ and none with $F(p,a)<\varepsilon$. For an increment with $F(p,a)=\varepsilon$, either choice is allowed. All choices of the optional increments give precisely the maximizers. At noncritical parameters the maximizer is unique, and critical parameters are locally finite away from zero.
\end{lemma}
\begin{proof}
For fixed $p$, $F(p,a)$ decreases strictly with $a$ and tends to zero, so (4) and multiplicativity give the asserted exponent choices. Only finitely many increments can satisfy $F(p,a)\ge\delta>0$, since
\begin{equation}
0<F(p,a)\le\frac{1}{p^a\log p}
\end{equation}
forces $p^a\le1/(\delta\log2)$; this bounds $p$ and $a$. Thus the choices produce finite global maximizers, and the stated uniqueness and local finiteness follow.
\end{proof}
This is the standard classical optimization framework of Alaoglu--Erd\H{o}s [1, \S3, Theorem 10], stated here with all maximizing ties. To check the reference $n_*$, take $\varepsilon_*=1/30$. The proposed exponents and the corresponding two sums are
\[
\begin{array}{c|rrrrr}
p&2&3&5&7&11\\
a&4&2&1&1&1\\
S_a(p)&30&12&5&7&11\\
S_{a+1}(p)&62&39&30&56&132
\end{array}
\]
For each column, we need
\begin{equation}
\left(1+\frac{1}{S_a(p)}\right)^{30}>p,\qquad
\left(1+\frac{1}{S_{a+1}(p)}\right)^{30}<p.
\end{equation}
The first comparison follows by retaining just the terms through degree $r$ in the binomial expansion, with $r=2,1,1,2,4$ respectively for $p=2,3,5,7,11$; each truncated sum $\sum_{j=0}^r\binom{30}{j}S_a(p)^{-j}$ exceeds $p$. For the second comparison, at $p=2$ we have
\[
\left(1+\frac{1}{62}\right)^{30}\le\sum_{j=0}^{30}\left(\frac{30}{62}\right)^j<\frac{1}{1-30/62}=\frac{31}{16}<2.
\]
At the other four primes $S_{a+1}(p)\ge30$ and $p\ge3$, so
\[
\left(1+\frac{1}{S_{a+1}(p)}\right)^{30}<e^{30/S_{a+1}(p)}\le e^{30/30}=e<3\le p.
\]
The remaining first-prime threshold at 13 satisfies $F(13,1)<1/30$, equivalently $14^{30}<13^{31}$ (a direct integer comparison). Since $z\mapsto\log(1+1/z)/\log z$ decreases strictly for $z>1$, the same upper inequality holds at every prime $p\ge13$. Lemma 2 now shows that
\[
n_*=2^4\cdot3^2\cdot5\cdot7\cdot11=55440
\]
is the unique classical maximizer at $\varepsilon_*$.

\section{Contact uniqueness and parameter order}
For completeness, we treat the cutoff and ties explicitly in the uniqueness and divisibility arguments; see Musin [3, v1, Theorem 3.9 and Corollary 3.10; v2, Theorem 3.6].
\begin{lemma}[Contacts are unique classical maximizers]
For any $n\in C_{k,\alpha}$, there is $\varepsilon_n>0$ for which $n$ is the unique global maximizer of $\rho(m)m^{-\varepsilon_n}$ over all positive integers $m$.
\end{lemma}
\begin{proof}
Let $\lambda$ support $n$. By Lemma 1, $\lambda>0$. Write $x_m=\log m$, $R_m=\log\rho(m)$, and $f(x)=x^\alpha$. For $m\in D\setminus\{n\}$, the tangent inequalities for the exponential and the strict concavity of $f$ give
\[
k\rho(n)^k(R_m-R_n)\le\rho(m)^k-\rho(n)^k\le\lambda(f(x_m)-f(x_n))<\lambda f'(x_n)(x_m-x_n).
\]
Consequently, with
\begin{equation}
\varepsilon_n=\frac{\lambda\alpha(\log n)^{\alpha-1}}{k\rho(n)^k}>0,
\end{equation}
$n$ uniquely maximizes $R_m-\varepsilon_n x_m$ over $m\in D$.

It remains to check that the strict comparison extends beyond the CA tail. Write $x_*=\log n_*$ and $R_*=\log\rho(n_*)$. Strict comparison with $n_*$ and its classical optimality at $\varepsilon_*=1/30$ imply
\begin{equation}
\varepsilon_n<\frac{R_n-R_*}{x_n-x_*}\le\varepsilon_*.
\end{equation}
The first inequality follows from the strict comparison on $D$; the second follows from $R_*-\varepsilon_*x_*\ge R_n-\varepsilon_*x_n$.
For any positive integer $a<n_*$, classical optimality of $n_*$ gives
\[
R_a-R_*\le\varepsilon_*(x_a-x_*)<\varepsilon_n(x_a-x_*),
\]
where the second inequality uses $x_a-x_*<0$. Thus $a$ is inferior to $n_*$, which is inferior to $n$, at parameter $\varepsilon_n$. The same strict comparison already holds for every other CA integer in $D$. Every global maximizer of the classical objective is CA by definition, hence lies either in $D$ or below $n_*$. These comparisons exclude every competitor, including distinct tied maximizers.
\end{proof}
\begin{lemma}[Order and divisibility]
Let $a<b$ be classical maximizers at positive parameters $\varepsilon_a,\varepsilon_b$, respectively. Then
\begin{equation}
\varepsilon_b\le\frac{\log\rho(b)-\log\rho(a)}{\log b-\log a}\le\varepsilon_a.
\end{equation}
If either maximizer is unique at its parameter, then $\varepsilon_b<\varepsilon_a$ and $a\mid b$. In particular, consecutive contacts form a divisibility chain; the same comparison applies between a contact and an intervening classical CA state.
\end{lemma}
\begin{proof}
The two optimality inequalities give (9). If $a$ is unique at $\varepsilon_a$, the upper inequality is strict; if $b$ is unique at $\varepsilon_b$, the lower inequality is strict. In either case $\varepsilon_b<\varepsilon_a$. Every increment in $a$ satisfies $F(p,j)\ge\varepsilon_a>\varepsilon_b$, so Lemma 2 makes that increment mandatory in $b$. Hence $a\mid b$. Contacts are unique at their associated parameters by Lemma 3.
\end{proof}

\section{Clean prime clusters and consecutive CA states}
Put $\phi(z)=\log(1+1/z)/\log z$ for $z>1$. This function is continuous and strictly decreasing from $+\infty$ to 0. For each prime $q$ and $a\ge2$, let $z_{q,a}>1$ be the unique point with $\phi(z_{q,a})=F(q,a)$. A closed interval $[v,v+H]$ is clean if it contains no such higher-power transition coordinate, including at its endpoints.
\begin{lemma}[Clean prime-rich windows]
For every $m\ge2$, there are clean intervals of a fixed width $H=H_m$ containing at least $m$ primes, arbitrarily far out.
\end{lemma}
\begin{proof}
Take $H$ from Section 1. For large $T$, if $z_{q,a}\in[T-H,2T+H]$ then $z_{q,a}\le3T$ and
\[
\phi(z_{q,a})\ge\frac{1}{8T\log T}.
\]
Indeed, $\log(1+1/z)\ge1/(z+1)$ and $\log z\le2\log T$ in this range. With (5) this yields
\[
q^a\log q\le8T\log T.
\]
Since $a\ge2$, we have $q=O(\sqrt{T\log T})$ and $a=O(\log T)$, with constants independent of $q,a$. Counting even composite $q$ overestimates the number of exceptional coordinates, which is therefore
\begin{equation}
O_H\left(\sqrt{T}(\log T)^{3/2}\right).
\end{equation}
Each exceptional coordinate spoils at most $H+1$ integer starts $v$. For fixed $m,K,H$, the resulting bound is of the same order as (10), and
\[
\sqrt{T}(\log T)^{3/2}=o\left(\frac{T}{(\log T)^K}\right).
\]
It is therefore smaller than the Maynard lower bound (1) for all sufficiently large $T$. Thus clean prime-rich windows exist for every sufficiently large $T$.
\end{proof}
\begin{lemma}[Consecutive classical transitions]
Suppose a clean window contains exactly $p_1<\cdots<p_r$. It produces numerically consecutive classical CA states
\begin{equation}
N_0<N_1<\cdots<N_r,\qquad N_i=N_0p_1\cdots p_i,\qquad p_i\nmid N_0.
\end{equation}
For clean prime-rich windows moving to infinity, $N_0\to\infty$.
\end{lemma}
\begin{proof}
The only critical parameters with coordinates in the window are the first-appearance events $\phi(p_i)$. They are distinct, and none coincides with a higher-power transition by cleanliness. Local finiteness in Lemma 2 gives noncritical gaps on both sides of each event, including an event at a window endpoint.

At the event $c=\phi(p_i)$, exactly one prime-power increment, namely $(p_i,1)$, is optional. Lemma 2 therefore gives exactly two maximizers at $c$, a smaller state $L$ and a larger state $R=Lp_i$. At noncritical parameters just above and just below $c$, these are respectively the unique maximizers. As the parameter decreases through the distinct events, the stable maximizers yield (11).

To verify numerical consecutiveness, suppose $L<M<R$, with $M$ a classical maximizer at some parameter $\varepsilon_M$. If $\varepsilon_M>c$, choose a noncritical $\varepsilon_L\in(c,\varepsilon_M)$ sufficiently close to $c$ so that $L$ is its unique maximizer. Applying (9) to $L<M$ gives $\varepsilon_M\le\varepsilon_L$, a contradiction. If $\varepsilon_M<c$, choose a noncritical $\varepsilon_R\in(\varepsilon_M,c)$ sufficiently close to $c$ so that $R$ is its unique maximizer. Applying (9) to $M<R$ gives $\varepsilon_R\le\varepsilon_M$, again a contradiction. Finally $\varepsilon_M=c$ is impossible because the only maximizers there are $L$ and $R$. Thus the two states are consecutive in the exact ordered CA sequence, even when all tied maximizers are retained.

Before $p_1$ enters, every smaller prime is already present, so $N_0$ is divisible by the product of all primes below $p_1$. As $p_1\to\infty$, this forces $N_0\to\infty$.
\end{proof}
\section{Size and slope estimates}
\begin{lemma}[Pre-event size bound]
For all sufficiently large primes $p$, if $N$ is a classical maximizer at a parameter $\varepsilon>\phi(p)$, then
\begin{equation}
\log N\le\theta(p)+O\left(\sqrt{p}(\log p)^{5/2}\right)\le5p.
\end{equation}
\end{lemma}
\begin{proof}
Every prime $q\mid N$ satisfies $q<p$. For each included increment $(q,a)$ with $a\ge2$, (5) and $\phi(p)\ge1/(2p\log p)$ give
\begin{equation}
q^a\log q\le2p\log p.
\end{equation}
Thus $q=O(\sqrt{p\log p})$, $a=O(\log p)$ and $\log q=O(\log p)$ for such increments. The first increments contribute at most $\theta(p)$ to $\log N$; counting higher increments with (13) gives the error term in (12). The final inequality follows from $\theta(p)\le4p$ and $\sqrt{p}(\log p)^{5/2}=o(p)$.
\end{proof}
\begin{lemma}[Strictly increasing block slopes]
For fixed $k\in\N^*$, $\alpha\in]0,1[$ and $H>0$, the successive slopes of the transformed states in (11) are strictly increasing, provided the clean window is sufficiently far out.
\end{lemma}
\begin{proof}
Let $N>1$ and let $p<q$ be fresh primes with $q-p\le H$. Put $t=\log N$, $d=\log p$, $d'=\log q$, and
\[
s_p=\frac{Y(Np)-Y(N)}{X(Np)-X(N)},\qquad
s_q=\frac{Y(Npq)-Y(Np)}{X(Npq)-X(Np)}.
\]
Both slopes are positive. With $A_k(z)=(1+1/z)^k-1$, multiplicativity gives
\[
\frac{Y(Npq)-Y(Np)}{Y(Np)-Y(N)}
=\left(1+\frac1p\right)^k\frac{A_k(q)}{A_k(p)}.
\]
Since $(z+1)^k-z^k$ is nondecreasing for $z\ge0$, $A_k(q)/A_k(p)\ge(p/q)^k$. Thus
\begin{equation}
\log\frac{Y(Npq)-Y(Np)}{Y(Np)-Y(N)}\ge-k\log(q/p)\ge-\frac{kH}{p}.
\end{equation}
To compare the abscissa increments, write
\[
M(t,d)=\int_0^1(t+ud)^{\alpha-1}\,du.
\]
The two increments are $\alpha dM(t,d)$ and $\alpha d'M(t+d,d')$. Set $c=(t+d)/(t+2d)$. For $0\le u\le1$ and $d'\ge d$,
\[
c(t+d+ud')-(t+ud)=\frac{(1-u)d^2+(t+d)u(d'-d)}{t+2d}\ge0.
\]
As $\alpha-1<0$, integration yields
\[
\frac{M(t,d)}{M(t+d,d')}\ge c^{\alpha-1},\qquad
\log\frac{M(t,d)}{M(t+d,d')}\ge\frac{(1-\alpha)d}{t+2d}.
\]
The second bound uses $\log(1+x)\ge x/(1+x)$ at $x=d/(t+d)$. Also
\[
\log(d/d')=-\log\left(1+\frac{\log(q/p)}{d}\right)\ge-\frac{H}{p\log p}.
\]
Combining the ordinate increment bound (14) with the abscissa increment ratio gives
\begin{equation}
\log\frac{s_q}{s_p}\ge
\underbrace{\frac{(1-\alpha)\log p}{\log N+2\log p}}_{\text{curvature gain}}
-\underbrace{\left(\frac{kH}{p}+\frac{H}{p\log p}\right)}_{\text{bounded-window costs}}.
\end{equation}
For consecutive states of a clean block, $N$ is the classical CA maximizer immediately before the appearance of $p$. Lemma 7 gives $\log N\le5p$ for all sufficiently large $p$. Hence, for fixed $k,\alpha,H$, concavity contributes a positive term of order at least $(1-\alpha)\log p/p$, while bounded prime gaps cost only $O_{k,H}(1/p)$. Since $2\log p\le p$ eventually, (15) implies
\begin{equation}
\log\frac{s_q}{s_p}\ge\frac1p\left(\frac{1-\alpha}{6}\log p-kH-\frac{H}{\log p}\right)>0.
\end{equation}
Here $k,\alpha,H$ are fixed while $p\to\infty$.
\end{proof}

\section{Bracketing the block: proof of Theorem 1}
For three points with $x_0<x_1<x_2$, strictly increasing successive slopes place the middle point strictly below the chord joining its neighbors. For any real $\lambda$, subtracting $\lambda x$ preserves this strict inequality, so at least one endpoint has larger $y-\lambda x$.

\begin{figure}[H]
\centering
\includegraphics[width=.55\linewidth]{figure1.pdf}
\caption{Schematic clean block with strictly increasing successive slopes $s_1<s_2<s_3<s_4$. All intermediate CA states lie strictly below the endpoint chord and are therefore not contacts. The chord need not be a supporting line.}
\end{figure}
Applying this to successive triples in a sufficiently distant block (11), Lemma 8 gives
\begin{equation}
N_1,\ldots,N_{r-1}\notin C_{k,\alpha}.
\end{equation}
Fix $M,J\in\N^*$ and put $m=\max\{M,2\}$. Choose a clean block furnished by Lemmas 5 and 6, far enough out that (17) holds, and with $N_0\ge b_J$. There are $r\ge m$ fresh prime labels. Let $j$ be the greatest contact index for which $b_j\le N_0$. It exists by Lemma 1, and $j\ge J$. Since $b_{j+1}>N_0$, if $b_{j+1}<N_r$ then Lemma 6 would put it among the excluded intermediate states, a contradiction. Therefore $N_r\le b_{j+1}$. By Lemmas 3 and 4, applied to these ordered classical CA states,
\[
b_j\mid N_0\mid N_r\mid b_{j+1}.
\]
Each $p_i$ is absent from $N_0$ and hence from $b_j$, but divides $N_r$ and hence $b_{j+1}$. Thus each distinct $p_i$ divides the integer $b_{j+1}/b_j$, and
\[
\omega\left(\frac{b_{j+1}}{b_j}\right)\ge r\ge m\ge M.
\]
This proves the cofinal assertion; successive-contact divisibility follows already from Lemma 4.\hfill$\square$

\paragraph{Open question (The endpoint $\alpha=1$).} For each fixed $k\in\N^*$, do consecutive contacts in the $\alpha=1$ family have quotients with arbitrarily many distinct prime factors, arbitrarily far out? The present proof uses the positive term proportional to $1-\alpha$ in (15)--(16); at $\alpha=1$ this term vanishes, so the argument does not resolve the endpoint.

\section*{AI assistance and formalization}
Generative AI tools produced most of the mathematical strategy, derivations and manuscript text. The author selected the research direction and directed the investigation. Codex assisted with the Lean 4 formalization. The present result makes no claim concerning the Riemann hypothesis.

The Lean 4 formalization proves Theorem 1 conditional on \texttt{QuantitativeMaynardRequired}, the fixed-shift specialization of Maynard's theorem stated in Section 1. The final declaration is \nolinkurl{fixed_level_target_of_quantitative_maynard}. Maynard's theorem itself is not formalized. A clean-checkout GitHub Actions run on 12 December 2026 compiled the sources, audited the declarations and replayed the exported proof using Lean 4.35.0 and pinned dependencies. The reported kernel axioms are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\noindent\url{https://github.com/LouisMlt/ca-contact-jumps}

\noindent Verified commit: \href{https://github.com/LouisMlt/ca-contact-jumps/tree/8da1e4115bc387ec7218b9de2d743fafa7db6850}{\texttt{8da1e4115bc387ec7218b9de2d743fafa7db6850}} (CI run \href{https://github.com/LouisMlt/ca-contact-jumps/actions/runs/49021234609}{49021234609}).

The manuscript has not undergone independent mathematical peer review.


\begin{thebibliography}{9}
\bibitem{alaoglu} L. Alaoglu and P. Erd\H{o}s, On highly composite and similar numbers, \emph{Trans. Amer. Math. Soc.} 56 (1944), 448--469. \url{https://www.renyi.hu/~p_erdos/1944-03.pdf}.
\bibitem{maynard} J. Maynard, Dense clusters of primes in subsets, \emph{Compos. Math.} 152 (2016), 1517--1554. \href{https://doi.org/10.1112/S0010437X16007296}{doi:10.1112/S0010437X16007296}.
\bibitem{musin} O. R. Musin, Higher-order colossally abundant numbers, arXiv:2609.33794 (2026), v1 (27 September 2026) and v2 (18 November 2026).
\end{thebibliography}
\end{document}